\documentclass[11pt]{amsart}

\usepackage[utf8]{inputenc}

\usepackage[T1]{fontenc}

\usepackage{amsmath,amssymb,amsthm}

\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}

\newtheorem{lemma}{Lemma}

\newtheorem{proposition}{Proposition}

\newtheorem{corollary}{Corollary}

\theoremstyle{definition}

\newtheorem{definition}{Definition}

\theoremstyle{remark}

\newtheorem*{remark}{Remark}

\newcommand{\C}{\mathbb{C}}

\newcommand{\N}{\mathbb{N}}

\newcommand{\R}{\mathbb{R}}

\DeclareMathOperator{\Li}{Li}

\DeclareMathOperator{\Res}{Res}

\renewcommand{\Re}{\operatorname{Re}}

\newcommand{\LD}[2][w]{{}_{-\infty}D_{#1}^{#2}}

\newcommand{\RL}[2][w]{{}_{c}D_{#1}^{#2}}

\title[The polylogarithm and Liouville fractional calculus]{The Polylogarithm as a Liouville Fractional Integral and a Related Fractional Differential Equation}

\author{Khaled Alhamadi}

\date{}



\begin{document}

\begin{abstract}

We study the polylogarithm $\Li_s(z)$ from the perspective of fractional calculus. For $\Re s>0$ and $\Re w<0$, we express $\Li_s(e^w)$ as the left Liouville fractional integral of order $s$ of the function $e^w/(1-e^w)$. This gives the classical Bose--Einstein integral representation.

We then consider a linear fractional differential equation with forcing term $\Li_s(e^w)$. Using the eigenfunction property of exponentials under the Liouville derivative, we obtain an explicit solution in the form of a series. This series defines a parameter-dependent function $R_{\alpha,s}(z;\lambda)$, for which we establish several properties, including a reduction to a classical polylogarithm, an expansion in polylogarithms, differential relations, and its meromorphic dependence on $\lambda$.

\end{abstract}

\maketitle


\section{Introduction}\label{sec:intro}

The polylogarithm is a classical special function \cite{Lewin,DLMF}: it contains the geometric series, the dilogarithm and, at $z=1$, the Riemann zeta function as special cases. Fractional calculus, which extends differentiation and integration to non-integer orders, is treated in the monographs \cite{SKM,KST,Diethelm,MillerRoss}.

This paper is inspired by the work of Fernandez \cite{F1}, who expressed the Lerch zeta function as a fractional derivative of an elementary function, and by the fractional differential relations subsequently obtained for it in \cite{F2}. The polylogarithm is a specialization of the Lerch transcendent, since $\Li_s(z)=z\Phi(z,s,1)$; in the notation of \cite{F1,F2}, this corresponds to setting the shift parameter equal to $1$. Their fractional representation therefore has a polylogarithmic specialization; however, after the natural change of variables, its integration direction differs from the horizontal left Liouville integral used here. Lin and Srivastava \cite{LinSrivastava} studied related families of Hurwitz--Lerch zeta functions and associated fractional-derivative and integral representations. These works place the present study in an established context. A further motivation is to introduce and examine the parameter-dependent function $R_{\alpha,s}(z;\lambda)$, which, to our knowledge, has not been isolated in this form and has useful connections with polylogarithms and fractional differential equations.

Our first result records a direct left Liouville integral representation for $\Li_s(e^w)$ in the variable $w$ (Section~\ref{sec:rep}). The resulting Bose--Einstein integral is classical; see \cite[Eq.~25.12.11]{DLMF}. We include it as a consequence of the fractional-integral identity, rather than as a new integral formula. We then take $\Li_s(e^w)$ as the forcing term in a linear fractional differential equation and obtain an explicit series solution (Section~\ref{sec:fde}). Finally, we study the parameter-dependent function $R_{\alpha,s}(z;\lambda)$ defined by that series (Section~\ref{sec:R}). In particular, we establish its reduction to a polylogarithm, its expansion in polylogarithms for $|\lambda|<1$, its Euler-operator relation, and its meromorphic structure in $\lambda$.

\subsection*{Preliminaries}

For $s,z\in\C$ with $|z|<1$ the polylogarithm is the Dirichlet-type series

\begin{equation}\label{eq:Li}
  \Li_s(z)=\sum_{n=1}^{\infty}\frac{z^{n}}{n^{s}},
\end{equation}

where $n^{s}=e^{s\log n}$ with $\log n\in\R$ \cite[\S25.12(ii)]{DLMF}; it converges absolutely for $|z|<1$ by comparison with a geometric series.

For a real lower limit $c$ and real $w>c$, the Riemann--Liouville fractional integral of order $s$ is

\begin{equation}\label{eq:RLint}
  \RL{-s}f(w)=\frac1{\Gamma(s)}\int_{c}^{w}(w-u)^{s-1}f(u)\,du,\qquad \Re s>0 .
\end{equation}

In this paper we use the Liouville case $c=-\infty$. For complex $w$, its integral is defined along the horizontal ray extending to the left from $w$. Substituting $u=w-r$ with $0\le r<\infty$ it becomes

\begin{equation}\label{eq:Lint}
  \LD{-s}f(w)=\frac1{\Gamma(s)}\int_{0}^{\infty}r^{s-1}f(w-r)\,dr,\qquad \Re s>0 .
\end{equation}

For complex $w$ the integral in~\eqref{eq:Lint} is taken along the horizontal ray extending to the left from $w$, with $r\in(0,\infty)$ and $\arg r=0$; see \cite{F1}.

\begin{definition}[Riemann--Liouville fractional derivative \cite{SKM,F1}]\label{def:RL}

Let $\Re\alpha\ge0$ and let $m=\lfloor\Re\alpha\rfloor+1$ be the smallest integer strictly greater than $\Re\alpha$. The Riemann--Liouville fractional derivative of order $\alpha$ is

\begin{equation}\label{eq:RLder}
\begin{split}
  \RL{\alpha}f(w)&=\frac{d^{m}}{dw^{m}}\,\RL{-(m-\alpha)}f(w)\\\\
  &=\frac1{\Gamma(m-\alpha)}\frac{d^{m}}{dw^{m}}\int_{c}^{w}(w-u)^{m-\alpha-1}f(u)\,du .
\end{split}
\end{equation}

For $\Re\alpha<0$ we set $\RL{\alpha}f:=\RL{-\alpha}f$, which is the Riemann--Liouville fractional integral of order $-\alpha$.

\end{definition}

When $c=-\infty$ the operator is the \emph{Liouville fractional derivative}. If $\alpha$ is a positive integer, then $m=\alpha+1$ and~\eqref{eq:RLder} reduces to the ordinary derivative $d^{\alpha}/dw^{\alpha}$. For the theory of these operators see \cite{SKM,KST}.

We shall use the Gamma integral in the form

\begin{equation}\label{eq:Gamma}
  \int_0^{\infty}r^{\sigma-1}e^{-nr}\,dr=\frac{\Gamma(\sigma)}{n^{\sigma}},\qquad \Re\sigma>0,\ n>0,
\end{equation}

which follows from Euler's integral for $\Gamma$ \cite[\S5.2(i)]{DLMF} by the substitution $r\mapsto nr$.

Finally, the key property that connects the polylogarithm with the Liouville derivative is that exponentials are eigenfunctions of it.

\begin{lemma}[Eigenfunction property]\label{lem:eig}

Let $s\in\C$ and let $k>0$ be real. Then

\[
  \LD[t]{s}\bigl(e^{kt}\bigr)=k^{s}e^{kt},\qquad k^{s}=e^{s\log k},\ \log k\in\R .
\]

\end{lemma}

This is \cite[Lemma~1.2]{F1}; see also \cite[Lemma~2.1]{F2}. We use it with $k=n\in\N$ and with $-s$ in place of $s$:

\begin{equation}\label{eq:eig}
  n^{-s}e^{nw}=\LD{-s}\bigl(e^{nw}\bigr),\qquad s\in\C,\ n\in\N .
\end{equation}


\section{Fractional integral representation of the polylogarithm}\label{sec:rep}

In this section we establish the representation of the polylogarithm in terms of the Liouville fractional integral, and show that it yields the classical Bose--Einstein integral representation of the polylogarithm \cite[\S25.12(ii)]{DLMF}.

\begin{theorem}[Liouville representation of the polylogarithm]\label{thm:main}

Let $\Re s>0$ and let $w\in\C$ satisfy $\Re w<0$. Then

\[
  \Li_s(e^{w})=\LD{-s}\!\left(\frac{e^{w}}{1-e^{w}}\right).
\]

\end{theorem}

The idea is to write $\Li_s(e^{w})$ as a series of exponentials that matches the form of Lemma~\ref{lem:eig}, and then to sum the geometric series inside the integral, after justifying the interchange of the infinite sum and the integration.

\begin{proof}

Let $z^{n}=e^{n\log z}$ and put $w=\log z$, so that $|z|=e^{\Re w}<1$. From definition~\eqref{eq:Li} we obtain

\begin{equation}\label{eq:p1}
  \Li_s(z)=\sum_{n=1}^{\infty}n^{-s}e^{n\log z},
  \qquad\text{or}\qquad
  \Li_s(e^{w})=\sum_{n=1}^{\infty}n^{-s}e^{nw}.
\end{equation}

Applying Lemma~\ref{lem:eig}, in the form~\eqref{eq:eig}, gives $n^{-s}e^{nw}=\LD{-s}(e^{nw})$, so we can write~\eqref{eq:p1} as

\begin{equation}\label{eq:p2}
  \Li_s(e^{w})=\sum_{n=1}^{\infty}\LD{-s}\bigl(e^{nw}\bigr).
\end{equation}

By the definition~\eqref{eq:RLint} of the Liouville fractional integral, \eqref{eq:p2} becomes

\[
  \Li_s(e^{w})=\sum_{n=1}^{\infty}\frac1{\Gamma(s)}\int_{-\infty}^{w}(w-u)^{s-1}e^{nu}\,du,
\]

or equivalently, by~\eqref{eq:Lint},

\[
  \Li_s(e^{w})=\frac1{\Gamma(s)}\sum_{n=1}^{\infty}\int_0^{\infty}t^{s-1}e^{nw}e^{-nt}\,dt .
\]

Since $\bigl|t^{s-1}e^{nw}e^{-nt}\bigr|=t^{\Re s-1}e^{n(\Re w-t)}$, the Gamma integral~\eqref{eq:Gamma} gives

\[
  \sum_{n=1}^{\infty}\int_0^{\infty}t^{\Re s-1}e^{n(\Re w-t)}\,dt=\Gamma(\Re s)\sum_{n=1}^{\infty}n^{-\Re s}e^{n\Re w}<\infty .
\]

This fact is direct since $\Re w<0$. Now we can apply the Fubini--Tonelli theorem \cite[Thm.~8.8]{Rudin} (in its series form, \cite[Thm.~1.38]{Rudin}) to interchange the sum and the integral:

\[
  \Li_s(e^{w})=\frac1{\Gamma(s)}\int_0^{\infty}t^{s-1}\Bigl(\sum_{n=1}^{\infty}e^{n(w-t)}\Bigr)dt .
\]

For $t\ge0$ we have $|e^{w-t}|<1$, so the geometric series sums to $e^{w-t}/(1-e^{w-t})$, resulting in

\[
  \Li_s(e^{w})=\frac1{\Gamma(s)}\int_0^{\infty}t^{s-1}\,\frac{e^{w-t}}{1-e^{w-t}}\,dt
  =\LD{-s}\!\left(\frac{e^{w}}{1-e^{w}}\right).\qedhere
\]

\end{proof}

The theorem gives at once a famous integral representation of the polylogarithm.

\begin{corollary}[Bose--Einstein integral representation]\label{cor:BE}

For $\Re s>0$ and $|z|<1$,

\[
  \Li_s(z)=\frac{z}{\Gamma(s)}\int_0^{\infty}\frac{t^{s-1}}{e^{t}-z}\,dt .
\]

\end{corollary}

\begin{proof}

For $z=0$ both sides vanish. Otherwise choose $w$ with $z=e^{w}$, where $\Re w=\log|z|<0$, and apply Theorem~\ref{thm:main}:

\[
  \Li_s(z)=\LD{-s}\!\left(\frac{e^{w}}{1-e^{w}}\right).
\]

Writing down the definition~\eqref{eq:Lint} of the Liouville integral gives

\[
  \Li_s(z)=\frac1{\Gamma(s)}\int_0^{\infty}t^{s-1}\,\frac{e^{w-t}}{1-e^{w-t}}\,dt .
\]

After substituting $z=e^{w}$ and simplifying, using $\dfrac{e^{w-t}}{1-e^{w-t}}=\dfrac{z}{e^{t}-z}$ (multiply numerator and denominator by $e^{t}$; the denominator does not vanish because $e^{t}\ge1>|z|$), we have the desired result:

\[
  \Li_s(z)=\frac{z}{\Gamma(s)}\int_0^{\infty}\frac{t^{s-1}}{e^{t}-z}\,dt .\qedhere
\]

\end{proof}


\section{Applications to fractional differential equations}\label{sec:fde}

Lemma~\ref{lem:eig} implies that the exponentials $e^{nw}$ are eigenfunctions of the Liouville derivative, and Theorem~\ref{thm:main} says that the polylogarithm is built from exactly these exponentials. Together they suggest applications to fractional differential equations. More precisely, we use $\Li_s(e^{w})$ as the forcing term of the equation

\begin{equation}\label{eq:FDE}
  \bigl(\LD{\alpha}-\lambda\bigr)y(w)=\Li_s(e^{w}),\qquad \alpha>0,\ s,\lambda\in\C,\ \lambda\ne n^{\alpha}\ \ (n\in\N).
\end{equation}

Here $\LD{\alpha}$ is the left-sided Liouville fractional derivative of Definition~\ref{def:RL} with $c=-\infty$. We work on the half-plane $\Re w<0$ and with functions given by series in $e^{nw}$; on this class the derivative and the series operations below are well defined, as the computation shows.

\medskip

\noindent\textbf{Solution.}

We seek a solution of~\eqref{eq:FDE} by the method of undetermined coefficients \cite{Diethelm,KST}. Since the forcing term is a power series in $e^{w}$, we take an exponential-series ansatz and determine its coefficients by substitution and comparison:

\begin{equation}\label{eq:ansatz}
  y(w)=\sum_{n=1}^{\infty}a_ne^{nw}.
\end{equation}

To substitute~\eqref{eq:ansatz} into~\eqref{eq:FDE}, we first express its fractional derivative using the defining Liouville integral. Let $m=\lfloor\alpha\rfloor+1$, so that $0<m-\alpha\le1$. Definition~\ref{def:RL} and~\eqref{eq:Lint} give

\begin{equation}\label{eq:Dy}
  \LD{\alpha}y(w)=\frac1{\Gamma(m-\alpha)}\frac{d^{m}}{dw^{m}}\int_0^{\infty}t^{m-\alpha-1}\Bigl(\sum_{n=1}^{\infty}a_ne^{n(w-t)}\Bigr)dt .
\end{equation}

\emph{Interchange of sum and integral.}

We want to write

\begin{equation}\label{eq:interchange}
  \int_0^{\infty}t^{m-\alpha-1}\sum_{n=1}^{\infty}a_ne^{n(w-t)}\,dt=\sum_{n=1}^{\infty}a_ne^{nw}\int_0^{\infty}t^{m-\alpha-1}e^{-nt}\,dt .
\end{equation}

To justify the interchange  we need a careful consideration of the domains. Fix a compact subset $K$ of the half-plane $\Re w<0$. There exists a constant $c>0$ such that

\[
  \Re w\le-c\qquad\text{for every } w\in K .
\]

So $|e^{n(w-t)}|=e^{n(\Re w-t)}\le e^{-nc}e^{-nt}$, and therefore

\[
  \sum_{n=1}^{\infty}\int_0^{\infty}\bigl|a_nt^{m-\alpha-1}e^{n(w-t)}\bigr|\,dt\le\sum_{n=1}^{\infty}|a_n|e^{-nc}\int_0^{\infty}t^{m-\alpha-1}e^{-nt}\,dt .
\]

By the Gamma integral~\eqref{eq:Gamma} with $\sigma=m-\alpha>0$,

\begin{equation}\label{eq:gam}
  \int_0^{\infty}t^{m-\alpha-1}e^{-nt}\,dt=\frac{\Gamma(m-\alpha)}{n^{m-\alpha}},
\end{equation}

and from this we obtain

\[
  \sum_{n=1}^{\infty}\int_0^{\infty}\bigl|a_nt^{m-\alpha-1}e^{n(w-t)}\bigr|\,dt\le\Gamma(m-\alpha)\sum_{n=1}^{\infty}\frac{|a_n|e^{-nc}}{n^{m-\alpha}} .
\]

Now let us assume that $|a_n|\le Cn^{p}$ for some constants $C>0$ and $p\in\R$ (we check at the end that the coefficients found below satisfy this). Then

\[
  \sum_{n=1}^{\infty}\int_0^{\infty}\bigl|a_nt^{m-\alpha-1}e^{n(w-t)}\bigr|\,dt\le\Gamma(m-\alpha)\,C\sum_{n=1}^{\infty}n^{p-m+\alpha}e^{-nc}<\infty .
\]

Since this is finite, the Fubini--Tonelli theorem \cite[Thm.~8.8]{Rudin} (applied with $f_n(t)=a_nt^{m-\alpha-1}e^{n(w-t)}$) allows us to interchange the summation and the integration, which proves~\eqref{eq:interchange}. By~\eqref{eq:gam} we now have

\begin{equation}\label{eq:star}
  \int_0^{\infty}t^{m-\alpha-1}\sum_{n=1}^{\infty}a_ne^{n(w-t)}\,dt=\Gamma(m-\alpha)\sum_{n=1}^{\infty}\frac{a_ne^{nw}}{n^{m-\alpha}} .
\end{equation}

\emph{Differentiation.}

Next we take the $m$-th derivative of~\eqref{eq:star}. Let us define

\[
  F_N(w)=\sum_{n=1}^{N}\frac{a_ne^{nw}}{n^{m-\alpha}} .
\]

Since the $F_N$ are entire functions, we can differentiate them:

\[
  F_N^{(j)}(w)=\sum_{n=1}^{N}\frac{a_nn^{j}e^{nw}}{n^{m-\alpha}},\qquad j=0,1,2,\dots,m .
\]

We show that these derivatives converge uniformly on every compact subset $K$ of $\Re w<0$. Recall that $\Re w\le-c$ on $K$. Then

\[
  \Bigl|\frac{a_nn^{j}e^{nw}}{n^{m-\alpha}}\Bigr|\le\frac{|a_n|n^{j}e^{-nc}}{n^{m-\alpha}}\le Cn^{p+j-m+\alpha}e^{-nc},
\]

and since $\sum_{n=1}^{\infty}Cn^{p+j-m+\alpha}e^{-nc}$ converges, it follows from the Weierstrass $M$-test \cite[Thm.~7.10]{RudinPMA} that the series $F_N^{(j)}$ converge uniformly on $K$ for every $j\le m$. By Weierstrass's theorem on locally uniform limits of holomorphic functions \cite[Thm.~10.28]{Rudin}, the limit $F=\lim_{N\to\infty}F_N$ is holomorphic on $\Re w<0$ and $F^{(m)}=\lim_{N\to\infty}F_N^{(m)}$. Therefore, for $j=m$ we have

\[
  F_N^{(m)}(w)=\sum_{n=1}^{N}\frac{a_nn^{m}e^{nw}}{n^{m-\alpha}}=\sum_{n=1}^{N}a_nn^{\alpha}e^{nw}\ \xrightarrow[N\to\infty]{}\ \sum_{n=1}^{\infty}a_nn^{\alpha}e^{nw}.
\]

Combining this with~\eqref{eq:Dy} and~\eqref{eq:star}, we find

\begin{equation}\label{eq:Dyfinal}
  \LD{\alpha}y(w)=\sum_{n=1}^{\infty}a_nn^{\alpha}e^{nw}.
\end{equation}

\emph{Substitution and comparison of coefficients.}

The left-hand side of~\eqref{eq:FDE} is therefore

\[
  \bigl(\LD{\alpha}-\lambda\bigr)y(w)=\sum_{n=1}^{\infty}a_nn^{\alpha}e^{nw}-\lambda\sum_{n=1}^{\infty}a_ne^{nw}.
\]

Both series converge absolutely, so we may combine them term by term, and we end up with

\[
  \bigl(\LD{\alpha}-\lambda\bigr)y(w)=\sum_{n=1}^{\infty}a_n\,(n^{\alpha}-\lambda)\,e^{nw}.
\]

Setting the left-hand side equal to the polylogarithm, by~\eqref{eq:FDE} and~\eqref{eq:Li}, we obtain

\[
  \sum_{n=1}^{\infty}a_n\,(n^{\alpha}-\lambda)\,e^{nw}=\sum_{n=1}^{\infty}\frac{e^{nw}}{n^{s}} .
\]

This holds for all $w$ with $\Re w<0$, in particular for real $w<0$, that is, with $x=e^{w}$ ranging over $(0,1)$. Both sides are power series in $x$ that converge on $(-1,1)$ and agree on $(0,1)$, a set with limit points in $(-1,1)$. By the uniqueness theorem for power series (the uniqueness theorem for power series \cite[Thm.~8.5]{RudinPMA}) we may compare the coefficients of $e^{nw}$ to find $a_n$:

\[
  \frac1{n^{s}}=a_n\,(n^{\alpha}-\lambda).
\]

Therefore, since $\lambda\ne n^{\alpha}$,

\[
  a_n=\frac1{n^{s}(n^{\alpha}-\lambda)} .
\]

Finally, these coefficients satisfy the growth condition that we assumed. Indeed, $|n^{\alpha}-\lambda|/n^{\alpha}=|1-\lambda n^{-\alpha}|$ tends to $1$ as $n\to\infty$ and is never $0$ (because $\lambda\ne n^{\alpha}$), so it is bounded below by some $c_0>0$ for all $n$. Hence $|a_n|\le c_0^{-1}n^{-\Re s-\alpha}$, which is of the form $Cn^{p}$. Thus all the steps above are justified, and a solution of the fractional differential equation~\eqref{eq:FDE} on $\Re w<0$ is

\begin{equation}\label{eq:sol}
  y(w)=\sum_{n=1}^{\infty}\frac{e^{nw}}{n^{s}(n^{\alpha}-\lambda)} .
\end{equation}

\begin{remark}

Within the class~\eqref{eq:ansatz} with polynomially bounded coefficients, the coefficients $a_n$ are forced, so~\eqref{eq:sol} is the only solution of this form. The equation can have other solutions: if $\lambda=\mu^{\alpha}$ for some real $\mu>0$, then $e^{\mu w}$ solves the homogeneous equation by Lemma~\ref{lem:eig} and may be added to~\eqref{eq:sol}.

\end{remark}

The solution~\eqref{eq:sol} introduces an interesting series, whose properties we study in the next section.


\section{Properties of the function \texorpdfstring{$R_{\alpha,s}(z;\lambda)$}{R(z;lambda)}}\label{sec:R}

\begin{definition}\label{def:R}

For $\alpha>0$, $s,\lambda\in\C$ with $\lambda\ne n^{\alpha}$ for all $n\in\N$, and $|z|<1$, define

\[
  R_{\alpha,s}(z;\lambda)=\sum_{n=1}^{\infty}\frac{z^{n}}{n^{s}(n^{\alpha}-\lambda)} .
\]

\end{definition}

Thus the solution~\eqref{eq:sol} is $y(w)=R_{\alpha,s}(e^{w};\lambda)$ for $\Re w<0$.

\medskip

\noindent\textbf{Convergence.}

Let $L\subset\C\setminus\{n^{\alpha}:n\in\N\}$ be compact and put $M=\max_{\lambda\in L}|\lambda|$. If $n^{\alpha}\ge2M$, then for every $\lambda\in L$

\[
  |n^{\alpha}-\lambda|\ge n^{\alpha}-M\ge\tfrac12n^{\alpha}.
\]

Since $\alpha>0$, only finitely many $n$ satisfy $n^{\alpha}<2M$; for each of them, $|n^{\alpha}-\lambda|/n^{\alpha}$ is continuous and positive on the compact set $L$, hence bounded below by a positive constant. Therefore there is $c_L>0$ with

\begin{equation}\label{eq:lower}
  |n^{\alpha}-\lambda|\ge c_L\,n^{\alpha}\qquad\text{for all } n\in\N,\ \lambda\in L .
\end{equation}

The same argument gives~\eqref{eq:lower} for all $n\ne N$ if $L$ is allowed to contain $N^{\alpha}$ but no other point $n^{\alpha}$. For $|z|\le r<1$ and $\lambda\in L$ we get

\[
  \Bigl|\frac{z^{n}}{n^{s}(n^{\alpha}-\lambda)}\Bigr|\le\frac{r^{n}\,n^{-\Re s-\alpha}}{c_L},
\]

and the right-hand side is summable. By the Weierstrass $M$-test \cite[Thm.~7.10]{RudinPMA} the series converges absolutely and uniformly for $|z|\le r$, $\lambda\in L$. Since every term is holomorphic in $z$ and in $\lambda$, Weierstrass's theorem \cite[Thm.~10.28]{Rudin} shows that $R_{\alpha,s}(z;\lambda)$ is jointly holomorphic on $\{(z,\lambda): |z|<1,\ \lambda\notin\{n^{\alpha}:n\in\N\}\}$. In particular, it is holomorphic in either variable when the other is fixed away from the excluded values.

The following proposition collects several properties of $R_{\alpha,s}$. In particular, the case $\lambda=0$ reduces to a classical polylogarithm of shifted order.

\begin{proposition}\label{prop:R}

Let $\alpha>0$ and $s\in\C$.

\begin{enumerate}

\renewcommand{\labelenumi}{(\arabic{enumi})}

\item \textup{(Reduction to $\Li$.)} For $\lambda=0$,

\[
  R_{\alpha,s}(z;0)=\Li_{s+\alpha}(z).
\]

\item \textup{(Expansion in polylogarithms.)} For $|\lambda|<1$,

\[
  R_{\alpha,s}(z;\lambda)=\sum_{k=0}^{\infty}\lambda^{k}\,\Li_{s+\alpha(k+1)}(z).
\]

\item \textup{(Euler operator.)} Let $\theta=z\,\dfrac{d}{dz}$. Then

\[
  \theta R_{\alpha,s}(z;\lambda)=R_{\alpha,s-1}(z;\lambda).
\]

\item \textup{(Derivatives in $\lambda$.)} For $m=0,1,2,\dots$,

\[
  \frac{\partial^{m}}{\partial\lambda^{m}}R_{\alpha,s}(z;\lambda)=m!\sum_{n=1}^{\infty}\frac{z^{n}}{n^{s}(n^{\alpha}-\lambda)^{m+1}} .
\]

\item \textup{(Poles and residues.)} For fixed $z$ with $0<|z|<1$, the function $\lambda\mapsto R_{\alpha,s}(z;\lambda)$ is meromorphic on $\C$, with simple poles exactly at $\lambda=N^{\alpha}$, $N\in\N$, and

\[
  \Res_{\lambda=N^{\alpha}}R_{\alpha,s}(z;\lambda)=-\frac{z^{N}}{N^{s}} .
\]

\item \textup{(Coefficientwise fractional Euler operator.)} Let $\theta=z\,d/dz$. For a holomorphic function $f(z)=\sum_{n=1}^{\infty}c_nz^n$ on the unit disk, define
\[
  \theta^{\alpha}f(z)=\sum_{n=1}^{\infty}n^{\alpha}c_nz^n.
\]
Then
\[
  (\theta^{\alpha}-\lambda)R_{\alpha,s}(z;\lambda)=\Li_s(z).
\]

\end{enumerate}

\end{proposition}

\begin{proof}[Proof of (1)]

Setting $\lambda=0$ (allowed, since $0\ne n^{\alpha}$),

\[
  R_{\alpha,s}(z;0)=\sum_{n=1}^{\infty}\frac{z^{n}}{n^{s}n^{\alpha}} .
\]

Trivially this is $\Li_{s+\alpha}(z)$, because $n^{s}n^{\alpha}=n^{s+\alpha}$.

\end{proof}

\begin{proof}[Proof of (2)]

Since $|\lambda|<1\le n^{\alpha}$ we have $|\lambda n^{-\alpha}|<1$, so

\[
  \frac1{n^{\alpha}-\lambda}=\frac1{n^{\alpha}}\cdot\frac1{1-\lambda n^{-\alpha}} .
\]

Expanding the geometric series gives

\[
  \frac1{n^{\alpha}-\lambda}=\sum_{k=0}^{\infty}\frac{\lambda^{k}}{n^{\alpha(k+1)}} .
\]

Substituting this into the definition yields

\[
  R_{\alpha,s}(z;\lambda)=\sum_{n=1}^{\infty}\frac{z^{n}}{n^{s}}\sum_{k=0}^{\infty}\frac{\lambda^{k}}{n^{\alpha(k+1)}}
  =\sum_{k=0}^{\infty}\lambda^{k}\sum_{n=1}^{\infty}\frac{z^{n}}{n^{s+\alpha(k+1)}} .
\]

The rearrangement of the two series is justified by the conditions $|\lambda|<1$ and $|z|<1$. To see this, let $a_{nk}=\lambda^{k}z^{n}n^{-s-\alpha(k+1)}$. Since $n^{-\alpha k}\le1$ we have $|a_{nk}|\le|z|^{n}n^{-\Re s-\alpha}|\lambda|^{k}$, hence

\[
  \sum_{n=1}^{\infty}\sum_{k=0}^{\infty}|a_{nk}|\le\Bigl(\sum_{n=1}^{\infty}\frac{|z|^{n}}{n^{\Re s+\alpha}}\Bigr)\Bigl(\sum_{k=0}^{\infty}|\lambda|^{k}\Bigr)<\infty,
\]

and the theorem on rearrangement of absolutely convergent double series \cite[Thm.~8.3]{RudinPMA} applies. The inner series is the polylogarithm $\Li_{s+\alpha(k+1)}(z)$, making

\[
  R_{\alpha,s}(z;\lambda)=\sum_{k=0}^{\infty}\lambda^{k}\,\Li_{s+\alpha(k+1)}(z).\qedhere
\]

\end{proof}

\begin{proof}[Proof of (3)]

The partial sums of the series defining $R_{\alpha,s}(z;\lambda)$ are holomorphic in $z$ and converge uniformly on compact subsets of $|z|<1$ (see the convergence discussion above). By Weierstrass's theorem on locally uniform limits of holomorphic functions \cite[Thm.~10.28]{Rudin} the series may be differentiated term by term:

\[
  \theta R_{\alpha,s}(z;\lambda)=z\frac{d}{dz}\Bigl(\sum_{n=1}^{\infty}\frac{z^{n}}{n^{s}(n^{\alpha}-\lambda)}\Bigr)=\sum_{n=1}^{\infty}\frac{n\,z^{n}}{n^{s}(n^{\alpha}-\lambda)} .
\]

Since $n/n^{s}=1/n^{s-1}$, this equals

\[
  \sum_{n=1}^{\infty}\frac{z^{n}}{n^{s-1}(n^{\alpha}-\lambda)}=R_{\alpha,s-1}(z;\lambda).\qedhere
\]

\end{proof}

\begin{proof}[Proof of (4)]

We differentiate term by term. For the $n$-th term

\[
  f_n(\lambda)=\frac{z^{n}}{n^{s}(n^{\alpha}-\lambda)}
\]

the first, second and third derivatives with respect to $\lambda$ are

\[
  f_n'(\lambda)=\frac{z^{n}}{n^{s}(n^{\alpha}-\lambda)^{2}},\qquad
  f_n''(\lambda)=\frac{2z^{n}}{n^{s}(n^{\alpha}-\lambda)^{3}},\qquad
  f_n'''(\lambda)=\frac{3!\,z^{n}}{n^{s}(n^{\alpha}-\lambda)^{4}},
\]

and in general (by induction on $m$, since $\frac{d}{d\lambda}(n^{\alpha}-\lambda)^{-j}=j\,(n^{\alpha}-\lambda)^{-j-1}$)

\[
  f_n^{(m)}(\lambda)=\frac{m!\,z^{n}}{n^{s}(n^{\alpha}-\lambda)^{m+1}} .
\]

To justify termwise differentiation, let $L\subset\C\setminus\{n^{\alpha}:n\in\N\}$ be compact. By~\eqref{eq:lower}, there is a constant $c_L>0$ such that
\[
  |n^{\alpha}-\lambda|\ge c_L n^{\alpha},
  \qquad \lambda\in L,\ n\in\N.
\]
Consequently,
\[
  |f_n^{(m)}(\lambda)|
  \le
  m!\,|z|^{n}n^{-\Re s-\alpha(m+1)}
  c_L^{-(m+1)},\qquad \lambda\in L.
\]
The right-hand side is summable because $|z|<1$. Thus, for every $m\ge0$, the series of $m$-th derivatives converges uniformly on compact subsets of the parameter domain. The theorem on termwise differentiation of locally uniformly convergent series of holomorphic functions therefore gives
\[
  \frac{\partial^{m}}{\partial\lambda^{m}}R_{\alpha,s}(z;\lambda)
  =m!\sum_{n=1}^{\infty}\frac{z^{n}}{n^{s}(n^{\alpha}-\lambda)^{m+1}}.\qedhere
\]

\end{proof}

\begin{proof}[Proof of (5)]

By the convergence discussion, $R_{\alpha,s}(z;\cdot)$ is holomorphic on $\C\setminus\{n^{\alpha}:n\in\N\}$. The points $n^{\alpha}$ are distinct and isolated, since $\alpha>0$. It remains to study the behaviour near each of them. For a simple pole at $N^{\alpha}$ the residue is given by (see \cite[Ch.~V]{Conway})

\[
  \Res_{\lambda=N^{\alpha}}R_{\alpha,s}(z;\lambda)=\lim_{\lambda\to N^{\alpha}}(\lambda-N^{\alpha})\,R_{\alpha,s}(z;\lambda).
\]

We can write $R_{\alpha,s}(z;\lambda)$ by separating the $N$-th term of the series:

\[
  R_{\alpha,s}(z;\lambda)=\sum_{\substack{n=1\\ n\ne N}}^{\infty}\frac{z^{n}}{n^{s}(n^{\alpha}-\lambda)}+\frac{z^{N}}{N^{s}(N^{\alpha}-\lambda)}
  =H_N(\lambda)+\frac{z^{N}}{N^{s}(N^{\alpha}-\lambda)},
\]

where

\[
  H_N(\lambda)=\sum_{\substack{n=1\\ n\ne N}}^{\infty}\frac{z^{n}}{n^{s}(n^{\alpha}-\lambda)} .
\]

Choose $r>0$ such that the closed disc $\overline D=\{|\lambda-N^{\alpha}|\le r\}$ contains no other point $n^{\alpha}$. The bound~\eqref{eq:lower} for $n\ne N$ (with $L=\overline D$) and the Weierstrass $M$-test show that the series for $H_N$ converges uniformly on $\overline D$, so $H_N$ is holomorphic in the open disc by Weierstrass's theorem on locally uniform limits of holomorphic functions \cite[Thm.~10.28]{Rudin}; in particular $H_N$ is bounded near $N^{\alpha}$. Substituting this form in the residue formula,

\[
  \Res_{\lambda=N^{\alpha}}R_{\alpha,s}(z;\lambda)=\lim_{\lambda\to N^{\alpha}}(\lambda-N^{\alpha})\Bigl[H_N(\lambda)+\frac{z^{N}}{N^{s}(N^{\alpha}-\lambda)}\Bigr]
\]

\[
  =\lim_{\lambda\to N^{\alpha}}(\lambda-N^{\alpha})H_N(\lambda)+\frac{z^{N}}{N^{s}}\lim_{\lambda\to N^{\alpha}}\frac{\lambda-N^{\alpha}}{N^{\alpha}-\lambda}.
\]

We take each limit separately. The first is

\[
  \lim_{\lambda\to N^{\alpha}}(\lambda-N^{\alpha})H_N(\lambda)=0,
\]

since $H_N$ is bounded near $N^{\alpha}$, and the second is

\[
  \lim_{\lambda\to N^{\alpha}}\frac{\lambda-N^{\alpha}}{N^{\alpha}-\lambda}=-1 .
\]

Therefore

\[
  \Res_{\lambda=N^{\alpha}}R_{\alpha,s}(z;\lambda)=-\frac{z^{N}}{N^{s}} .
\]

Since $z\ne0$ this residue is non-zero, and $H_N$ is holomorphic at $N^{\alpha}$, so $R_{\alpha,s}(z;\cdot)$ has a \emph{simple} pole at $N^{\alpha}$. As $N$ was arbitrary, $R_{\alpha,s}(z;\cdot)$ is meromorphic on $\C$ with simple poles exactly at the points $N^{\alpha}$.

\end{proof}

\begin{proof}[Proof of (6)]
The defining series of $R_{\alpha,s}$ converges locally uniformly in the unit disk. Multiplication of its $n$-th coefficient by $n^{\alpha}$ preserves the radius of convergence, since it introduces only polynomial growth in $n$. Hence the series defining $\theta^{\alpha}R_{\alpha,s}$ converges locally uniformly for $|z|<1$. By the definition of $R_{\alpha,s}$,
\[
\begin{aligned}
(\theta^{\alpha}-\lambda)R_{\alpha,s}(z;\lambda)
&=\sum_{n=1}^{\infty}\frac{n^{\alpha}z^n}{n^s(n^{\alpha}-\lambda)}
 -\lambda\sum_{n=1}^{\infty}\frac{z^n}{n^s(n^{\alpha}-\lambda)}\\
&=\sum_{n=1}^{\infty}\frac{z^n}{n^s}
=\Li_s(z).
\end{aligned}
\]
This proves the identity.
\end{proof}


\section{Conclusion}\label{sec:concl}

We have studied the polylogarithm from the point of view of fractional calculus. The first result expresses $\Li_s(e^w)$ as a left Liouville fractional integral for $\Re s>0$ and $\Re w<0$. The classical Bose--Einstein integral representation follows by writing this fractional integral explicitly.

We have also considered the fractional differential equation with forcing term $\Li_s(e^w)$. The exponential eigenfunction property of the Liouville derivative leads to the series solution
\[
  y(w)=\sum_{n=1}^{\infty}\frac{e^{nw}}{n^s(n^{\alpha}-\lambda)},
\]
under the stated condition $\lambda\ne n^{\alpha}$. The solution is unique within the class of exponential series with polynomially bounded coefficients; no uniqueness claim is made here for a larger function space.

The series defines $R_{\alpha,s}(z;\lambda)$. Its properties include the reduction $R_{\alpha,s}(z;0)=\Li_{s+\alpha}(z)$, an expansion in polylogarithms for $|\lambda|<1$, the relation with the Euler operator, explicit formulas for derivatives with respect to $\lambda$, and a meromorphic continuation in $\lambda$ with simple poles at $\lambda=N^{\alpha}$ and residues $-z^N/N^s$ when $0<|z|<1$. The fractional Euler-operator identity in Proposition~\ref{prop:R} gives another way to express the equation satisfied by this function.

Several questions remain open. One may study the analytic continuation of $R_{\alpha,s}(z;\lambda)$ beyond the disk $|z|<1$ and its behaviour as the parameter $s$ varies. It would also be natural to consider an analogue in which $n$ is replaced by $n+x$, in connection with the Lerch transcendent and the work in \cite{F1}. Other fractional operators, such as the Weyl or Caputo derivatives, may lead to related equations; see \cite{Diethelm,KST}. Finally, uniqueness of solutions of~\eqref{eq:FDE} in suitable function spaces remains a separate question, as noted in Section~\ref{sec:fde}.



\begin{thebibliography}{99}



\bibitem{F1} A. Fernandez, The Lerch zeta function as a fractional derivative, \emph{Banach Center Publ.} \textbf{118} (2019), 113--124. \href{https://doi.org/10.4064/bc118-7}{10.4064/bc118-7}; arXiv:1804.07936.



\bibitem{F2} A. Fernandez and J.-D. Djida, Fractional differential relations for the Lerch zeta function, \emph{Arch. Math.} \textbf{117} (2021), 515--527. \href{https://doi.org/10.1007/s00013-021-01654-5}{10.1007/s00013-021-01654-5}; arXiv:2006.01046.



\bibitem{LinSrivastava} S.-D. Lin and H. M. Srivastava, Some families of the Hurwitz--Lerch zeta functions and associated fractional derivative and other integral representations, \emph{Appl. Math. Comput.} \textbf{154} (2004), 725--733. DOI: \href{https://doi.org/10.1016/S0096-3003(03)00746-X}{10.1016/S0096-3003(03)00746-X}.

\bibitem{DLMF} F. W. J. Olver, A. B. Olde Daalhuis, D. W. Lozier, B. I. Schneider, R. F. Boisvert, C. W. Clark, B. R. Miller, and B. V. Saunders (eds.), \emph{NIST Digital Library of Mathematical Functions}, National Institute of Standards and Technology, \S5.2, \S25.12, and \S25.14. \url{https://dlmf.nist.gov/}.



\bibitem{Lewin} L. Lewin, \emph{Polylogarithms and Associated Functions}, North-Holland, 1981.



\bibitem{SKM} S. G. Samko, A. A. Kilbas, and O. I. Marichev, \emph{Fractional Integrals and Derivatives: Theory and Applications}, Gordon and Breach, 1993.




\bibitem{Erdelyi} A. Erd\'elyi, W. Magnus, F. Oberhettinger, and F. G. Tricomi, \emph{Higher Transcendental Functions}, Vol.~I, McGraw--Hill, New York, 1953.

\bibitem{MillerRoss} K. S. Miller and B. Ross, \emph{An Introduction to the Fractional Calculus and Fractional Differential Equations}, John Wiley \& Sons, New York, 1993.
\bibitem{Diethelm} K. Diethelm, \emph{The Analysis of Fractional Differential Equations: An Application-Oriented Exposition Using Differential Operators of Caputo Type}, Springer, 2010. \href{https://doi.org/10.1007/978-3-642-14574-2}{10.1007/978-3-642-14574-2}.



\bibitem{KST} A. A. Kilbas, H. M. Srivastava, and J. J. Trujillo, \emph{Theory and Applications of Fractional Differential Equations}, North-Holland Mathematics Studies \textbf{204}, Elsevier, 2006.



\bibitem{Rudin} W. Rudin, \emph{Real and Complex Analysis}, 3rd ed., McGraw-Hill, 1987.



\bibitem{RudinPMA} W. Rudin, \emph{Principles of Mathematical Analysis}, 3rd ed., McGraw-Hill, 1976.



\bibitem{Conway} J. B. Conway, \emph{Functions of One Complex Variable I}, 2nd ed., Graduate Texts in Mathematics \textbf{11}, Springer, 1978.





\end{thebibliography}
\end{document}